\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}{Lemma}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}

\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\braket}[2]{\langle #1|#2\rangle}
\newcommand{\ketbra}[2]{|#1\rangle\langle #2|}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\BC}{\operatorname{BC}}
\newcommand{\lmin}{\lambda_{\min}}
\newcommand{\lmax}{\lambda_{\max}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\shat}{\hat s}
\newcommand{\sh}{\hat\sigma}
\newcommand{\xh}{\hat x}
\newcommand{\hb}{\bar H}
\newcommand{\eps}{\varepsilon}
\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}

\title{Copy complexity of sample-based quantum linear systems}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In a sample-based quantum linear system the matrix is an unknown density matrix $\sigma$ with eigenvalues in $[\lmin,\lmax]$, available only through copies, and the task is to prepare the state proportional to $\sigma^{-1}\ket b$ for a known $\ket b$ to infidelity $\delta$. We bound the number of copies that any protocol needs, with joint measurements, adaptive steps and any workspace allowed.\\
Every protocol needs $n\ge 0.0154/(\lmin\delta)$ copies in every dimension, for $\kappa=\lmax/\lmin\ge3$ and $\delta\le0.0075$.\\
In dimension $d\ge\kappa+1$, when the class admits at least $\kappa$ eigenvalues equal to $\lmin$ beside $\lmax$, every protocol needs $n\ge0.0102\,\lmax/(\lmin^2\delta)$ copies.\\
For qubits and every $\delta$, every protocol needs $n\ge(0.107/\lmin^2)\ln(1/(11.66\,\delta))$ copies when $\lmin\le0.1$.\\
A protocol that combines tomography with weak one-copy exchange steps prepares the solution with $O(d/(\lmin\delta))$ copies in fixed dimension $d$ and, for qubits, with $6\lceil0.85/(\lmin\delta)\rceil$ copies when $\delta\le6.98\cdot10^{-4}\lmin^2$.\\
A collective qubit protocol in the Schur basis needs $80/(\lmin\delta)+145\ln(1/\delta)/\lmin^2$ copies for every $\delta\le1/2$.\\
Together these bounds give the qubit copy complexity $\Theta\bigl(1/(\lmin\delta)+\ln(1/\delta)/\lmin^2\bigr)$ for $\lmin\le1/4$ and $\delta\le0.0075$.
\end{abstract}

\section{Introduction}

Most quantum algorithms for linear systems take the matrix as a circuit, an oracle or a block encoding. In the sample-based model the matrix is instead a density matrix $\sigma$ that the algorithm receives only as copies of a quantum state. Density matrix exponentiation~\cite{LMR14} turns copies of $\sigma$ into the evolution $e^{-i\sigma t}$, and $\Theta(t^2/\eps)$ copies are necessary and sufficient for an evolution to accuracy $\eps$~\cite{KLLOY17}; a non-asymptotic analysis of the sample complexity of this and related simulation tasks is given in~\cite{GKPPW24}. Such evolutions are the input of quantum linear system solvers, and a sample-based linear solver built on Krylov-state sampling, together with bounds for that approach, is given in~\cite{PJA26}.

This paper asks how many copies of $\sigma$ are needed to prepare the solution state $\sigma^{-1}\ket b/\|\sigma^{-1}\ket b\|$ for a known vector $\ket b$, by any protocol at all. The protocol may measure jointly, act adaptively and use any workspace; only the number $n$ of copies counts. Lower bounds in this model hold for every algorithm built from copies, including those based on density matrix exponentiation. To our knowledge no lower bound for this task has been stated.

\subsection{Results}

Write $\cK=\cK(d,\lmin,\lmax)$ for the set of density matrices on $\C^d$ with all eigenvalues in $[\lmin,\lmax]$ and $\kappa=\lmax/\lmin$. The error of a protocol is the worst-case infidelity over $\cK$ (Section~\ref{sec:setting}). The main results are the following.

\begin{itemize}
\item \emph{Lower bound in every dimension} (Theorem~\ref{thm:lb}, Corollary~\ref{cor:anyd}). For $\kappa\ge3$ and $\delta\le0.0075$ every protocol uses $n\ge0.0154/(\lmin\delta)$ copies. If the class admits a spectrum with $\lmax$ once and at least $\kappa$ eigenvalues equal to $\lmin$, the bound grows to $0.0102\,\lmax/(\lmin^2\delta)$ (Corollary~\ref{cor:big}).
\item \emph{An exchange protocol} (Theorem~\ref{thm:stage2}, Corollaries~\ref{cor:qubit} and~\ref{cor:fixedd}). Tomography on half of the copies, followed by weak exchange steps between a one-qudit register and one fresh copy at a time, reaches $\delta\le6(d-1)/(\lmin n)$ for $n\ge8000d^5/\lmin^3$. For qubits this matches the lower bound up to a constant for $\delta\le6.98\cdot10^{-4}\lmin^2$.
\item \emph{Lower bounds at moderate accuracy} (Propositions~\ref{prop:two} and~\ref{prop:ring}). For qubits with $\lmin\le0.1$, every protocol with $\delta<0.0083$ uses more than $0.2/\lmin^2$ copies, and every protocol with error $\delta$ uses at least $(0.107/\lmin^2)\ln(1/(11.66\,\delta))$ copies.
\item \emph{A collective protocol for qubits} (Theorems~\ref{thm:order0}, \ref{thm:orderk} and~\ref{thm:log}). A count in the basis $(b,b^\perp)$ followed by one isometry on the remaining copies, built from the lowering operator in the Schur basis, needs $80/(\lmin\delta)+145\ln(1/\delta)/\lmin^2$ copies for every $\delta\le1/2$.
\item \emph{Qubit copy complexity} (Corollary~\ref{cor:theta}). For $\lmin\le1/4$ and $\delta\le0.0075$ the number of copies needed for qubits is $\Theta\bigl(1/(\lmin\delta)+\ln(1/\delta)/\lmin^2\bigr)$.
\end{itemize}

Table~\ref{tab:results} collects the bounds. The constants are not optimized; Section~\ref{sec:scope} states how far apart they are.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{5.3cm}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}p{5.6cm}@{}}
\toprule
Quantity & Previous best bound & This paper \\
\midrule
Copies needed, any $d\ge2$, $\kappa\ge3$, $\delta\le0.0075$ & none stated, to our knowledge & $n\ge0.0154/(\lmin\delta)$ (Cor.~\ref{cor:anyd}) \\
Copies needed, admissible $d'$ with $d'-1\ge\kappa$ & & $n\ge0.0102\,\lmax/(\lmin^2\delta)$ (Cor.~\ref{cor:big}) \\
Copies that suffice, qubits, $\delta\le6.98\cdot10^{-4}\lmin^2$ & estimate and prepare: $O(1/(\lmin^2\delta))$ & $n=6\lceil0.85/(\lmin\delta)\rceil$ (Cor.~\ref{cor:qubit}) \\
Error with $n$ copies, fixed $d$, $n\ge8000d^5/\lmin^3$ & & $\delta\le6(d-1)/(\lmin n)$ (Cor.~\ref{cor:fixedd}) \\
Copies needed, qubits, $\delta<0.0083$, $\lmin\le0.1$ & & $n>0.2/\lmin^2$ (Prop.~\ref{prop:two}) \\
Copies needed, qubits, every $\delta$, $\lmin\le0.1$ & & $n\ge(0.107/\lmin^2)\ln(1/(11.66\,\delta))$ (Prop.~\ref{prop:ring}) \\
Copies that suffice, qubits, every $\delta\le1/2$ & & $n=80/(\lmin\delta)+145\ln(1/\delta)/\lmin^2$ (Thm.~\ref{thm:log}) \\
Qubit copy complexity, $\lmin\le1/4$, $\delta\le0.0075$ & & $\Theta\bigl(1/(\lmin\delta)+\ln(1/\delta)/\lmin^2\bigr)$ (Cor.~\ref{cor:theta}) \\
\bottomrule
\end{tabular}
\caption{Bounds on the copy complexity of preparing $\sigma^{-1}\ket b$ to infidelity $\delta$. Empty cells: to our knowledge no bound has been stated.}
\label{tab:results}
\end{table}

\subsection{Methods}

The lower bounds rest on a simple observation (Lemma~\ref{lem:classical}): if every state of a hard family is a mixture of fixed states with weights that depend on the unknown parameter, then $n$ copies of it can be simulated by $n$ independent classical samples, and any quantum protocol becomes a classical decision rule with values in the states. The mixedness of $\sigma$ enters here, and the purity of the target enters through the loss. A hypercube family of rotated spectra, mixtures of pure real states with densities $|\braket uz|^{\kappa-1}$ on the sphere, and a bound on their affinity then give Theorem~\ref{thm:lb}. At moderate accuracy, Proposition~\ref{prop:ring} uses a ring of complex states, a reduction to pure inputs by a depolarizing channel, and a telescoping argument on the Choi matrix in the Dicke basis.

The exchange protocol rotates a register towards the target by weak two-body steps, each of which uses one fresh copy, so that the copies act as a bath whose first moment is the desired rotation. The collective protocol for qubits uses that $\sigma^{-1}\propto 1-\sigma$ for qubits, so the target depends linearly on the coherence $\bra{b^\perp}\sigma\ket b$ once the population $\bra{b^\perp}\sigma\ket{b^\perp}$ is known. A lowering operator on the copies estimates this ratio coherently, and a family of weights in the Schur basis, defined by an iteration, makes the map an isometry with error that is exponentially small in $n\lmin^2$.

\section{Setting and notation}\label{sec:setting}

Let $\cK(d,\lmin,\lmax)$ be the set of density matrices on $\C^d$ with all eigenvalues in $[\lmin,\lmax]$, where $0<\lmin\le\lmax$, and let $\kappa=\lmax/\lmin$. The vector $\ket b\in\C^d$ is a known unit vector. For $\sigma\in\cK$ the target is the unit vector
\[
x_\sigma=\frac{\sigma^{-1}b}{\|\sigma^{-1}b\|}.
\]
An $n$-copy protocol is a quantum channel $T$ from $(\C^d)^{\otimes n}$ to $\C^d$. This includes measurements, adaptive operations and any workspace, which is traced out at the end. Its error on $\cK$ is
\[
\delta(T)=\sup_{\sigma\in\cK}\Bigl(1-\bra{x_\sigma}T(\sigma^{\otimes n})\ket{x_\sigma}\Bigr).
\]
Discarding copies turns an $n$-copy protocol into an $n'$-copy protocol with the same error for every $n'\ge n$, so the error of the best protocol does not increase with $n$.

Norms: $\|\cdot\|$ is the operator norm, $\|\cdot\|_2$ the Hilbert-Schmidt norm and $\|\cdot\|_1$ the trace norm. For two probability measures, $\TV$ is the total variation distance and $\BC(P,Q)=\int\sqrt{dP\,dQ}$ the Bhattacharyya coefficient; recall $\TV(P,Q)\le\sqrt{1-\BC(P,Q)^2}$ and $\BC(P^{\otimes n},Q^{\otimes n})=\BC(P,Q)^n$. In the upper bounds we write $L=\lmin$ and
\[
F(\sigma,b)=\tr\sigma^{-1}-\bra{x_\sigma}\sigma^{-1}\ket{x_\sigma}\le\frac{d-1}{L},
\]
the trace of $\sigma^{-1}$ on the orthogonal complement of $x_\sigma$.

\section{Lower bounds at high accuracy}\label{sec:lb}

\subsection{Reduction to a classical experiment}

\begin{lemma}\label{lem:classical}
Let $z\mapsto\omega_z$ be a measurable family of states on $\C^d$ and let $Q_s$ be probability measures on the same space, indexed by $s$, with $\sigma_s=\E_{z\sim Q_s}\omega_z$. For every $n$-copy channel $T$,
\[
T(\sigma_s^{\otimes n})=\E_{(z_1,\dots,z_n)\sim Q_s^{\otimes n}}\,\rho(z_1,\dots,z_n),\qquad \rho(z_1,\dots,z_n)=T(\omega_{z_1}\otimes\cdots\otimes\omega_{z_n}).
\]
\end{lemma}

\begin{proof}
For independent $z_i\sim Q_s$, $\sigma_s^{\otimes n}=\E\bigotimes_i\omega_{z_i}$ by multilinearity of the tensor product in finite dimension, and $T$ is linear and continuous.
\end{proof}

The loss $\ell(s,\rho)=1-\bra{x_s}\rho\ket{x_s}$ is linear in $\rho$. By the lemma, the error of $T$ at $\sigma_s$ equals the risk $\E_{Q_s^{\otimes n}}\ell(s,\rho(Z))$ of the state-valued decision rule $\rho(\cdot)$ in the classical experiment $\{Q_s^{\otimes n}\}$. Every lower bound on the classical minimax risk over state-valued rules is therefore a lower bound for every quantum protocol. For a pure $\sigma$ the decomposition is trivial; the method uses that the states of $\cK$ are mixed. The purity of the targets enters through $\ell$: a single output cannot be close to two different pure targets.

\subsection{The hard family}

Fix $\kappa\ge3$ and an integer $2\le d'\le d$ with
\begin{equation}\label{eq:hyp}
(d-1)\lmin+\lmax\le1\le(d'-1)\lmin+(d-d'+1)\lmax.
\end{equation}
Put $w=(d'-1)\lmin+\lmax\le1$, $\lambda'=\lmin/w=1/(d'-1+\kappa)$ and $\mu'=\kappa\lambda'$, so that $\mu'+(d'-1)\lambda'=1$. For $\eps>0$ and $s\in\{\pm1\}^{d'-1}$, with coordinates indexed by $k=2,\dots,d'$, let
\[
u_s=c_1\Bigl(e_1+\eps\sum_{k=2}^{d'}s_ke_k\Bigr),\qquad c_1^2=\frac1{1+(d'-1)\eps^2},
\]
$\sigma'_s=\lambda'1+(\mu'-\lambda')\ketbra{u_s}{u_s}$ on $\operatorname{span}(e_1,\dots,e_{d'})$, and
\[
\sigma_s=w\,\sigma'_s\oplus\tau,\qquad \tau=\frac{1-w}{d-d'}\,1\ \text{ on }\operatorname{span}(e_{d'+1},\dots,e_d),
\]
with $\tau$ absent if $d'=d$ (then~\eqref{eq:hyp} forces $w=1$). Let $b=e_1$.

The eigenvalues of $\sigma_s$ are $w\mu'=\lmax$ once, $w\lambda'=\lmin$ with multiplicity $d'-1$, and $(1-w)/(d-d')$ with multiplicity $d-d'$. The last value lies in $[\lmin,\lmax]$ exactly when~\eqref{eq:hyp} holds, and the trace is $w+(1-w)=1$, so $\sigma_s\in\cK$.

Since $\sigma'^{-1}_s=(1/\lambda')(1-\gamma\ketbra{u_s}{u_s})$ with $\gamma=(\kappa-1)/\kappa$, the vector $\sigma_s^{-1}e_1$ is proportional to $e_1-\gamma c_1^2(e_1+\eps\sum_ks_ke_k)$, and
\begin{equation}\label{eq:target}
x_s=c_0\Bigl(e_1-a\sum_{k=2}^{d'}s_ke_k\Bigr),\qquad a=\frac{(\kappa-1)\eps}{1+\kappa(d'-1)\eps^2},\qquad c_0^2=\frac1{1+(d'-1)a^2}.
\end{equation}
In particular $a\le(\kappa-1)\eps$.

\begin{lemma}[Loss split]\label{lem:split}
Let $A=(d'-1)a^2\le1/16$. There are functions $\tilde\ell_k(\pm,\rho)\ge0$, $k=2,\dots,d'$, with $\ell(s,\rho)\ge\sum_k\tilde\ell_k(s_k,\rho)$ for every $s$ and every state $\rho$, and $\tilde\ell_k(+,\rho)+\tilde\ell_k(-,\rho)\ge c_0^2a^2$.
\end{lemma}

\begin{proof}
Let $v_k(s_k)=c_0(as_ke_1+e_k)$. Each $v_k$ is orthogonal to $x_s$, and the Gram matrix $\braket{v_k}{v_l}=c_0^2(a^2s_ks_l+\delta_{kl})$ has largest eigenvalue $c_0^2(1+(d'-1)a^2)=1$. Hence $\sum_k\ketbra{v_k}{v_k}\le1-\ketbra{x_s}{x_s}$ and $\ell(s,\rho)\ge\sum_k\ell_k(s_k,\rho)$ with $\ell_k(s_k,\rho)=\bra{v_k(s_k)}\rho\ket{v_k(s_k)}$. Also $\ell_k(+,\rho)+\ell_k(-,\rho)=2c_0^2(a^2\rho_{11}+\rho_{kk})\ge2c_0^2a^2\rho_{11}$.

Outputs with small $\rho_{11}$ need a separate argument. Write $x_s=c_0e_1+x_r$ with $\|x_r\|^2=1-c_0^2$. By the triangle inequality for $\|\rho^{1/2}\cdot\|$ and since the compression of $\rho$ to $e_1^\perp$ has trace $1-\rho_{11}$,
\[
\bra{x_s}\rho\ket{x_s}^{1/2}\le c_0\rho_{11}^{1/2}+(1-c_0^2)^{1/2}(1-\rho_{11})^{1/2}.
\]
The right side increases in $\rho_{11}$ up to $\rho_{11}=c_0^2\ge16/17$. So for $\rho_{11}\le1/2$ the fidelity is at most $(c_0+(1-c_0^2)^{1/2})^2/2=1/2+\sqrt A/(1+A)$, and $\ell(s,\rho)\ge1/2-\sqrt A\ge1/4$ for every $s$.

Define $\tilde\ell_k=\ell_k$ if $\rho_{11}>1/2$ and $\tilde\ell_k=1/(4(d'-1))$ otherwise. In the first case $\ell\ge\sum_k\tilde\ell_k$ and $\tilde\ell_k(+)+\tilde\ell_k(-)\ge2c_0^2a^2\rho_{11}>c_0^2a^2$. In the second case $\ell\ge1/4=\sum_k\tilde\ell_k$, and $\tilde\ell_k(+)+\tilde\ell_k(-)=1/(2(d'-1))\ge8a^2\ge c_0^2a^2$ because $a^2\le A/(d'-1)\le1/(16(d'-1))$.
\end{proof}

\subsection{The ensemble and its affinity}

Let $p=(\kappa-1)/2\ge1$. For a unit vector $u\in\R^{d'}$ let $q_u$ be the probability density proportional to $|\braket uz|^{2p}$ on the real unit sphere $S^{d'-1}$.

\begin{lemma}\label{lem:ensemble}
(i) $\E_{z\sim q_u}\ketbra zz=\lambda'1+(\mu'-\lambda')\ketbra uu$.\\
(ii) For unit vectors $u,u'$ at angle $\psi$ and $t=\sin^2(\psi/2)$,
\[
\BC(q_u,q_{u'})=\frac{\int_0^\pi|\cos^2f-t|^p\,df}{\int_0^\pi\cos^{2p}f\,df}\ \ge\ 1-\frac I2\,t,\qquad I=\frac{(\kappa-1)^2}{\kappa-2}.
\]
\end{lemma}

\begin{proof}
(i) By invariance under the orthogonal maps that fix $u$, the expectation is $m\ketbra uu+\frac{1-m}{d'-1}(1-\ketbra uu)$ with $m=\E_{q_u}\braket uz^2$. Let $g$ be a standard Gaussian vector in $\R^{d'}$, $g=Rz$ with $R=\|g\|$ independent of the uniform $z$. Then $\E|g_u|^{2r}=\E R^{2r}\,\E_{\mathrm{unif}}|\braket uz|^{2r}$, and
\[
m=\frac{\E_{\mathrm{unif}}|\braket uz|^{2p+2}}{\E_{\mathrm{unif}}|\braket uz|^{2p}}=\frac{\E|g_u|^{2p+2}/\E|g_u|^{2p}}{\E R^{2p+2}/\E R^{2p}}=\frac{2p+1}{2p+d'}=\frac{\kappa}{\kappa+d'-1}=\mu',
\]
and $(1-m)/(d'-1)=\lambda'$.

(ii) Both densities are homogeneous of degree $2p$, so the radial parts cancel and $\BC(q_u,q_{u'})=\E|XY|^p/\E|X|^{2p}$ with $X=\braket ug$, $Y=\braket{u'}g$. In polar coordinates of the plane of $u,u'$, with $u,u'$ at angles $\mp\psi/2$, $XY=r^2\cos(f+\psi/2)\cos(f-\psi/2)=r^2(\cos^2f-t)$, which gives the formula. For $p\ge1$ the map $t\mapsto|c-t|^p$ is convex, so $|\cos^2f-t|^p\ge\cos^{2p}f-pt\cos^{2p-2}f$. With $\int_0^\pi\cos^{2p-2}f\,df=\frac{2p}{2p-1}\int_0^\pi\cos^{2p}f\,df$ this gives $\BC\ge1-\frac{2p^2}{2p-1}t=1-\frac I2t$.
\end{proof}

By part (i), $\sigma_s$ is the mixture, with weight $w$, of the pure states $\ketbra zz$, $z\sim q_{u_s}$, and, with weight $1-w$, of the fixed state $\tau/(1-w)$. So Lemma~\ref{lem:classical} applies with $Q_s=w\,q_{u_s}+(1-w)\delta_*$, where $*$ labels the fixed state. If $s$ and $s'$ differ in one coordinate, then $\braket{u_s}{u_{s'}}=1-2\eps^2c_1^2$, so $\sin^2(\psi/2)=\eps^2c_1^2\le\eps^2$ and $\BC(Q_s,Q_{s'})=1-w+w\BC(q_{u_s},q_{u_{s'}})\ge1-wI\eps^2/2$. With $(1-y)^{2n}\ge1-2ny$ for $y\in[0,1]$,
\begin{equation}\label{eq:tv}
\TV\bigl(Q_s^{\otimes n},Q_{s'}^{\otimes n}\bigr)\le\sqrt{1-\BC(Q_s,Q_{s'})^{2n}}\le\sqrt{nwI}\,\eps.
\end{equation}

\subsection{The lower bound}

\begin{theorem}\label{thm:lb}
Let $\kappa\ge3$ and let $2\le d'\le d$ be an integer with~\eqref{eq:hyp}. Let $w=(d'-1)\lmin+\lmax$ and $C_0=8192/132651\approx0.06176$.
\begin{enumerate}
\item[(i)] If $nw\ge\frac{64}9(d'-1)(\kappa-2)$, every $n$-copy protocol has error $\delta\ge C_0(d'-1)(\kappa-2)/(nw)$.
\item[(ii)] Every protocol with error $\delta\le0.0075$ uses
\[
n\ \ge\ \frac{C_0\,(d'-1)(\kappa-2)}{(d'-1+\kappa)\,\lmin\,\delta}
\]
copies.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Take $\eps=2/(3\sqrt{nwI})$. Since $\kappa(\kappa-2)\le(\kappa-1)^2$,
\[
\kappa(d'-1)\eps^2=\frac{4\kappa(\kappa-2)(d'-1)}{9nw(\kappa-1)^2}\le\frac{4(d'-1)}{9nw}\le\frac1{16(\kappa-2)}\le\frac1{16},
\]
so $\frac{16}{17}(\kappa-1)\eps\le a\le(\kappa-1)\eps$ and
\[
\frac{1024}{2601}\,\frac{(d'-1)(\kappa-2)}{nw}\le A=(d'-1)a^2\le\frac49\,\frac{(d'-1)(\kappa-2)}{nw}\le\frac1{16}.
\]
Thus Lemma~\ref{lem:split} applies and $c_0^2=1/(1+A)\ge16/17$. By Lemma~\ref{lem:classical} and Lemma~\ref{lem:split}, for every $s$, $\delta\ge\E_s\ell(s,\rho(Z))\ge\sum_k\E_s\tilde\ell_k(s_k,\rho(Z))$, with $\E_s$ under $Q_s^{\otimes n}$. Average over $s$ uniform. For each $k$, group the $2^{d'-2}$ pairs $(s^{k+},s^{k-})$ of points that differ only in coordinate $k$:
\[
\E_{s^{k+}}\tilde\ell_k(+,\rho)+\E_{s^{k-}}\tilde\ell_k(-,\rho)\ge\int\min\bigl(dQ^{\otimes n}_{s^{k+}},dQ^{\otimes n}_{s^{k-}}\bigr)\bigl(\tilde\ell_k(+,\rho)+\tilde\ell_k(-,\rho)\bigr)\ge c_0^2a^2(1-\TV).
\]
With~\eqref{eq:tv} and $\sqrt{nwI}\,\eps=2/3$,
\[
\delta\ge(d'-1)\frac{c_0^2a^2}{2}\Bigl(1-\frac23\Bigr)=\frac{c_0^2A}6\ge\frac16\cdot\frac{16}{17}\cdot\frac{1024}{2601}\,\frac{(d'-1)(\kappa-2)}{nw}=C_0\frac{(d'-1)(\kappa-2)}{nw}.
\]

(ii) Let $N_0=\lceil\frac{64}9(d'-1)(\kappa-2)/w\rceil$ and $N=\max(n,N_0)$. Discarding $N-n$ copies turns the protocol into an $N$-copy protocol with the same error, so (i) gives $\delta\ge C_0(d'-1)(\kappa-2)/(Nw)$. If $N=n$ this is the claim, since $w=(d'-1+\kappa)\lmin$. Otherwise $N=N_0$ and $N_0w\le\frac{64}9(d'-1)(\kappa-2)+w$, so with $w\le1$ and $(d'-1)(\kappa-2)\ge1$,
\[
\delta\ge\frac{C_0}{64/9+w/((d'-1)(\kappa-2))}\ge\frac{9C_0}{73}>0.0076,
\]
which contradicts $\delta\le0.0075$.
\end{proof}

\begin{corollary}[every dimension]\label{cor:anyd}
Let $\kappa\ge3$ and $(d-1)\lmin+\lmax\le1\le\lmin+(d-1)\lmax$. Every protocol with error $\delta\le0.0075$ uses
\[
n\ \ge\ \frac{C_0(\kappa-2)}{(\kappa+1)\lmin\delta}\ \ge\ \frac{C_0/4}{\lmin\delta}\ \ge\ \frac{0.0154}{\lmin\delta}
\]
copies.
\end{corollary}

\begin{proof}
Take $d'=2$ in Theorem~\ref{thm:lb} and use $(\kappa-2)/(\kappa+1)\ge1/4$ for $\kappa\ge3$.
\end{proof}

The hypothesis of Corollary~\ref{cor:anyd} says only that both $\lmin$ and $\lmax$ occur as eigenvalues in the class; without it, $\cK$ coincides with a class with a smaller $\lmax$ or a larger $\lmin$.

\begin{corollary}\label{cor:big}
Under the hypotheses of Theorem~\ref{thm:lb}, every protocol with error $\delta\le0.0075$ uses $n\ge\frac{C_0}2\min(d'-1,\kappa)(1-2/\kappa)/(\lmin\delta)$ copies. If some $d'$ with~\eqref{eq:hyp} has $d'-1\ge\kappa$, then
\[
n\ \ge\ \frac{C_0}2\,\frac{\lmax-2\lmin}{\lmin^2\delta}\ \ge\ \frac{C_0}6\,\frac{\lmax}{\lmin^2\delta}\ \ge\ 0.0102\,\frac{\lmax}{\lmin^2\delta}.
\]
\end{corollary}

\begin{proof}
Write $(d'-1)(\kappa-2)/(d'-1+\kappa)=\frac{(d'-1)\kappa}{d'-1+\kappa}(1-2/\kappa)$ and use $\alpha\beta/(\alpha+\beta)\ge\min(\alpha,\beta)/2$. For $d'-1\ge\kappa$ the minimum is $\kappa$ and $\kappa(1-2/\kappa)/\lmin=(\lmax-2\lmin)/\lmin^2$; finally $\lmax-2\lmin\ge\lmax/3$ for $\kappa\ge3$.
\end{proof}

For example, $\lmax=1/2$ and $d-1=1/(2\lmin)$ with $d'=d$ satisfy~\eqref{eq:hyp} with $w=1$, and Theorem~\ref{thm:lb} gives $n\ge\frac{C_0}4(1-4\lmin)/(\lmin^2\delta)$. The condition $d\ge\kappa+1$ is necessary for the second part of Corollary~\ref{cor:big} but not sufficient: an admissible $d'$ with $d'-1\ge\kappa$ must exist.

\subsection{A two-point bound for qubits}

\begin{proposition}\label{prop:lecam}
Let $d=d'=2$, $\kappa\ge3$ and $\lmin=1/(1+\kappa)$. For every $n$ and every $\eps>0$, every $n$-copy protocol has error
\[
\delta\ \ge\ \frac{\min(a^2,1)}{1+a^2}\Bigl(1-\sqrt{1-\BC(q_{u_+},q_{u_-})^{2n}}\Bigr),\qquad a=\frac{(\kappa-1)\eps}{1+\kappa\eps^2},
\]
with $u_\pm$ as in the hard family for $s=\pm1$ and $\BC$ given by Lemma~\ref{lem:ensemble}(ii).
\end{proposition}

\begin{proof}
Here $w=1$ and the two targets are $x_\pm=c_0(e_1\mp ae_2)$ with $\braket{x_+}{x_-}=(1-a^2)/(1+a^2)$. The largest eigenvalue of $\ketbra{x_+}{x_+}+\ketbra{x_-}{x_-}$ is $1+|\braket{x_+}{x_-}|$, so $\ell(+,\rho)+\ell(-,\rho)\ge1-|\braket{x_+}{x_-}|=2\min(a^2,1)/(1+a^2)$ for every state $\rho$. By Lemma~\ref{lem:classical}, $\delta\ge\frac12\bigl(\E_+\ell(+,\rho)+\E_-\ell(-,\rho)\bigr)\ge\frac12(1-\TV)\cdot2\min(a^2,1)/(1+a^2)$, and $\TV\le\sqrt{1-\BC^{2n}}$.
\end{proof}

Proposition~\ref{prop:lecam} needs no condition on $n$. Table~\ref{tab:sdp} compares it and Theorem~\ref{thm:lb}(i) with the exact optimum over all protocols for the real rotation family $\sigma_\theta=R(\theta)\operatorname{diag}(1-\lmin,\lmin)R(\theta)^{\mathsf T}$ with $b=e_1$, which is a semidefinite program after the Schur-Weyl reduction. Both bounds lie below the optimum.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}rrccc@{}}
\toprule
$\kappa$ & $n$ & Exact optimum & Proposition~\ref{prop:lecam} & Theorem~\ref{thm:lb}(i) \\
\midrule
4 & 16 & 0.0750 & 0.0220 & 0.0077 \\
4 & 24 & 0.0570 & 0.0154 & 0.0051 \\
4 & 40 & 0.0405 & 0.0096 & 0.0031 \\
4 & 56 & 0.0320 & 0.0070 & 0.0022 \\
9 & 16 & 0.1480 & 0.0645 & \\
9 & 40 & 0.0790 & 0.0303 & \\
\bottomrule
\end{tabular}
\caption{Real qubit family: exact optimal error over all $n$-copy protocols and the two lower bounds. Theorem~\ref{thm:lb}(i) needs $n\ge\frac{64}9(\kappa-2)$, that is $n\ge15$ for $\kappa=4$ and $n\ge50$ for $\kappa=9$.}
\label{tab:sdp}
\end{table}

\section{An exchange protocol}\label{sec:exchange}

Write $L=\lmin$ and let $\cK_L$ be the set of density matrices $\sigma$ on $\C^d$ with $\sigma\ge L\cdot1$; it contains $\cK$, and $L\le1/d\le1/2$. All statements of this section hold for complex states, every $b$ and degenerate spectra.

\paragraph{The protocol.} Stage~1 measures $n_1$ copies, forms an estimate, and projects it in Hilbert-Schmidt norm onto $\cK_L$ (for qubits: the Bloch vector is shortened to length at most $1-2L$). The set is convex and contains $\sigma$, so the projection does not increase the distance to $\sigma$. Write $\sh$ for the result, $\xh=x_{\sh}$, $P=\ketbra{\xh}{\xh}$ and $P^\perp=1-P$. Stage~2 prepares a register $Q=\C^d$ in $\xh$ and repeats $N$ times: apply $U=e^{-iH}$ to $Q$ and a fresh copy $C$ of $\sigma$, then discard the copy, where
\[
Z=\mathrm{SWAP}\cdot\bigl(P\otimes P^\perp\sh^{-1}\bigr),\qquad H=\frac iN\bigl(Z^\dagger-Z\bigr).
\]
The output is $Q$. The protocol uses $n=n_1+N$ copies, is deterministic and uses no postselection. For qubits $Z$ exchanges one excitation between the copy and $Q$, a weak partial swap towards the direction $P^\perp\sh^{-1}\xh$.

\begin{theorem}\label{thm:stage2}
Let $\sigma,\sh\in\cK_L$, $\omega=\|\sigma-\sh\|/L\le1/2$ and $N\ge2.5/L$. The output $\rho$ of stage~2, started from $\xh$, satisfies
\[
\sqrt{1-\bra{x_\sigma}\rho\ket{x_\sigma}}\ \le\ \sqrt{\frac{F(\sh,b)}N+\frac{(d-1)\omega}{LN}}+\frac{2.5\,\omega}{L\sqrt N}+\frac{1.9765}{L^{3/2}N}+\frac{2.34375}{L^2N}+4.75\,\omega^2.
\]
\end{theorem}

\begin{proof}
\emph{Basic facts.} Let $E=\sh^{-1}(\sigma-\sh)$, so $\sigma=\sh(1+E)$ and $\|E\|\le\omega$, and let $\beta=-P^\perp E\xh=-P^\perp\sh^{-1}\sigma\xh$, so $|\beta|\le\omega$. From the definition, $Z(q\otimes c)=\braket{\xh}q\,(P^\perp\sh^{-1}c)\otimes\xh$ and $Z^\dagger(q\otimes c)=\braket{\xh}c\,\xh\otimes\sh^{-1}P^\perp q$. Hence $Z^2=0$, the ranges of $Z$ and $Z^\dagger$ are orthogonal, and $\|H\|=\|P^\perp\sh^{-1}\|/N\le1/(LN)$. The partial trace over the copy is
\[
\hb=\tr_C\bigl[H(1\otimes\sigma)\bigr]=\frac iN\bigl(\ketbra\beta\xh-\ketbra\xh\beta\bigr),\qquad\|\hb\|=|\beta|/N,
\]
and $\psi_k=e^{-ik\hb}\xh=\cos(k|\beta|/N)\,\xh+\sin(k|\beta|/N)\,\beta/|\beta|$ is a rotation in the plane of $\xh$ and $\beta$. Let $H'=H-\hb\otimes1$, so that $\tr_C[H'(1\otimes\sigma)]=0$, let $h'=\|H'\|$ and $\xi=\|H\|+\|\hb\|$. Since $L\le1/2$ and $\omega\le1/2$, $h'\le\xi\le(1/L+\omega)/N\le1.25/(LN)$, and $\xi\le1/2$ because $N\ge2.5/L$. Let $\rho_k$ be the state of $Q$ after $k$ steps, $P_k=\ketbra{\psi_k}{\psi_k}$, $Q_k=1-P_k$ and $f_k=\tr(\rho_kQ_k)$, with $f_0=0$.

\emph{Step 1: one step.} Since $Q_{k+1}=e^{-i\hb}Q_ke^{i\hb}$, we have $f_{k+1}=\tr[(\rho_k\otimes\sigma)W^\dagger(Q_k\otimes1)W]$ with $W=e^{i\hb}e^{-iH}$. The function $W(t)=e^{it\hb}e^{-itH}$ has $j$-th derivative of norm at most $\xi^j$, $W'(0)=-iH'$ and $W''(0)=[\hb,H']-H'^2$. So $W=1-iH'+W_2+R$ with $W_2=-H'^2/2+[\hb,H']/2$, $\|W_2\|\le\xi^2/2$ and $\|R\|\le\xi^3/6$. Expand $W^\dagger\Pi W$ with $\Pi=Q_k\otimes1$. The terms linear in $H'$ and the terms with $[\hb,H']$ have the form $\tr[(X\otimes\sigma)H']$ for operators $X$ on $Q$, and these vanish because $\tr_C[(1\otimes\sigma)H']=0$. The second-order term is
\[
D_k=\tr\bigl[(\rho_k\otimes\sigma)\bigl(H'\Pi H'-\tfrac12\{H'^2,\Pi\}\bigr)\bigr],
\]
and the rest is at most $2\|R\|+2h'(\|W_2\|+\|R\|)+(\|W_2\|+\|R\|)^2\le1.68\,\xi^3$ for $\xi\le1/2$. Hence $f_{k+1}\le f_k+D_k+2\xi^3$.

\emph{Step 2: the second-order term.} Split $\rho_k=P_k\rho_kP_k+Q_k\rho_kQ_k+X+X^\dagger$ with $X=P_k\rho_kQ_k$, $\|X\|_1\le\sqrt{f_k}$. The first block is $(1-f_k)P_k$; since $\Pi(P_k\otimes\sigma)=0$ the anticommutator does not contribute, and it gives $(1-f_k)N_k\le N_k$ with $N_k=\tr[(P_k\otimes\sigma)H'\Pi H']\ge0$. The second block gives $-\tr[(Q_k\rho_kQ_k\otimes\sigma)H'(1-\Pi)H']\le0$. For $X$, $\Pi(X\otimes\sigma)=0$ removes one of the three terms and the other two are at most $\frac32h'^2\|X\|_1$; with $X^\dagger$ the off-diagonal part is at most $3h'^2\sqrt{f_k}$. Hence $f_{k+1}\le f_k+N_k+3h'^2\sqrt{f_k}+2\xi^3$.

\emph{Step 3: the noise term.} $\sqrt{N_k}=\|(Q_k\otimes1)H'(\ket{\psi_k}\otimes\sigma^{1/2})\|_2$. Replacing $\psi_k$ and $Q_k$ by $\xh$ and $P^\perp$ changes it by at most $h'(\|Q_k-P^\perp\|+\|\psi_k-\xh\|)\le2h'|\beta|\le2h'\omega$. For $k=0$, $(P^\perp\otimes1)H'(\xh\otimes c)=-\frac iN\bigl[(P^\perp\sh^{-1}c)\otimes\xh+\beta\otimes c\bigr]$. Summing over an eigen-decomposition of $\sigma$, the cross term equals $2\operatorname{Re}\bra\xh\sigma\sh^{-1}P^\perp\ket\beta=-2|\beta|^2$, and
\[
N^2N_0=\tr\bigl(P^\perp\sh^{-1}\sigma\sh^{-1}P^\perp\bigr)-|\beta|^2\le F(\sh,b)+(d-1)\frac{\|\sigma-\sh\|}{L^2},
\]
using $\tr(P^\perp\sh^{-1}P^\perp)=F(\sh,b)$ and $\tr(P^\perp\sh^{-2}P^\perp)\le(d-1)/L^2$.

\emph{Step 4: the recursion.} With $c=3h'^2$ and $e=\max_kN_k+2\xi^3$, the inequality $f_{k+1}\le f_k+c\sqrt{f_k}+e$ implies $\sqrt{f_k}\le\sqrt{ke}+kc/2$ by induction, since $(\alpha+\beta)^2+c(\alpha+\beta)+e\le(\sqrt{\alpha^2+e}+\beta+c/2)^2$ for $\alpha=\sqrt{ke}$, $\beta=kc/2$, and $\sqrt{\alpha^2+e}=\sqrt{(k+1)e}$. Therefore
\[
\sqrt{f_N}\le\sqrt{NN_0}+2\sqrt N h'\omega+\sqrt{2N\xi^3}+\tfrac32Nh'^2,
\]
and with $h',\xi\le1.25/(LN)$ these are the first four terms of the theorem ($\sqrt{2\cdot1.25^3}=1.9764\ldots$, $\frac32\cdot1.25^2=2.34375$).

\emph{Step 5: the ideal rotation against the target.} $\sigma^{-1}b=(1+E)^{-1}\sh^{-1}b$, so $x_\sigma$ is proportional to $v=(1+E)^{-1}\xh=(1-p)\xh+\beta+r$ with $p=\bra\xh E\ket\xh$, $r=E^2(1+E)^{-1}\xh$, $|p|\le\omega$, $\|r\|\le\omega^2/(1-\omega)$ and $\|v\|\ge1/(1+\omega)$. With $\psi_N=\cos|\beta|\,\xh+\sin|\beta|\,\beta/|\beta|$, the component of $(1-p)\xh+\beta$ orthogonal to $\psi_N$ has length $|(|\beta|\cos|\beta|-\sin|\beta|)+p\sin|\beta||\le\omega^3/3+\omega^2$. So
\[
\sqrt{1-|\braket{\psi_N}{x_\sigma}|^2}\le(1+\omega)\Bigl(\omega^2+\frac{\omega^3}3+\frac{\omega^2}{1-\omega}\Bigr)\le4.75\,\omega^2\qquad(\omega\le1/2).
\]

\emph{Step 6.} For unit vectors $x,\psi$ and every state $\rho$, $\sqrt{1-\bra x\rho\ket x}\le\sqrt{1-\bra\psi\rho\ket\psi}+\sqrt{1-|\braket x\psi|^2}$: write $1-\ketbra xx=(1-\ketbra xx)(\ketbra\psi\psi+1-\ketbra\psi\psi)$ and take Hilbert-Schmidt norms against $\rho^{1/2}$. Steps 4 to 6 give the theorem.
\end{proof}

\begin{lemma}[two stages]\label{lem:twostage}
Let stage~1 produce $\sh\in\cK_L$ with $M_2\ge\E\|\sh-\sigma\|^2$ and $M_4\ge\E\|\sh-\sigma\|^4$, and let $N\ge2.5/L$. For every $\eta>0$ the protocol has
\[
\delta\le\frac{16M_4}{L^4}+(1+\eta)\frac{d-1}{LN}\Bigl(1+\frac{\sqrt{M_2}}L\Bigr)+4\Bigl(1+\frac1\eta\Bigr)\Bigl[\frac{6.25M_2}{L^4N}+\frac{3.91}{L^3N^2}+\frac{5.5}{L^4N^2}+\frac{22.6M_4}{L^4}\Bigr].
\]
\end{lemma}

\begin{proof}
On the event $\omega>1/2$ bound the infidelity by $1$; its probability is at most $16M_4/L^4$. On the complement, Theorem~\ref{thm:stage2} reads $\sqrt{1-F}\le y+z_1+z_2+z_3+z_4$ with $y^2\le(d-1)(1+\omega)/(LN)$. Use $(y+z)^2\le(1+\eta)y^2+(1+1/\eta)z^2$, $(z_1+\dots+z_4)^2\le4\sum z_i^2$, and $\E\omega\le\sqrt{M_2}/L$, $\E\omega^2\le M_2/L^2$, $\E\omega^4\le M_4/L^4$.
\end{proof}

\begin{corollary}[qubits]\label{cor:qubit}
Let $d=2$ and $n$ be a multiple of $6$. Measure each Pauli observable on $n/6$ copies and run stage~2 with $N=n/2$. For $n\ge5/L$,
\[
\delta\le\frac4{Ln}+\frac{8.49}{L^2n^{3/2}}+\frac{7268}{L^4n^2}+\frac{125.12}{L^3n^2}.
\]
In particular $\delta\le5.1/(Ln)$ for $n\ge7300/L^3$, so $n=6\lceil0.85/(L\delta)\rceil$ copies suffice whenever $\delta\le6.98\cdot10^{-4}L^2$. For every $\delta$, $n=O(1/(L\delta)+1/(L^2\sqrt\delta))$ copies suffice.
\end{corollary}

\begin{proof}
With $m$ copies per axis the error $e$ of the Bloch vector has $\E|e|^2\le3/m$ and $\E|e|^4\le15/m^2$: per axis the variance is at most $1/m$ and $\E e_i^4\le3/m^2$, since the fourth central moment of one $\pm1$ outcome with mean $s_i$ is $(1-s_i^2)(1+3s_i^2)\le4/3$, and the axes are independent. As $\|\sh-\sigma\|=|e|/2$ before the projection, $M_2=3/(4m)$ and $M_4=15/(16m^2)$. Lemma~\ref{lem:twostage} with $\eta=1$, $N=n/2$ and $m=n/6$ gives the bound; $N\ge2.5/L$ is $n\ge5/L$. For $n\ge7300/L^3$ and $L\le1/2$ the four terms are at most $(4+0.071+0.996+0.009)/(Ln)$. The last claim follows by making each term at most $\delta/4$.
\end{proof}

For $d=2$ the class is in effect the set of qubit states with spectrum $(\mu,1-\mu)$, $\lmin\le\mu\le1/2$, and $\lmin+\lmax=1$, which is the hypothesis of Corollary~\ref{cor:anyd}. So for $\kappa\ge3$ and $\delta\le6.98\cdot10^{-4}\lmin^2$ the qubit copy complexity lies between $0.0154/(\lmin\delta)$ and $6\lceil0.85/(\lmin\delta)\rceil$.

\begin{corollary}[fixed dimension]\label{cor:fixedd}
Let $(G_a)_{a=1}^{d^2-1}$ be an orthonormal basis of the traceless Hermitian matrices. Measure each $G_a$ on the same number of copies, $n/2$ copies in all ($n$ a multiple of $2(d^2-1)$), and run stage~2 with $N=n/2$. Then $\delta\le6(d-1)/(Ln)$ for $n\ge8000d^5/L^3$. With $n^{3/4}$ copies for stage~1 instead, $\limsup_{n\to\infty}n\,\delta_n\le\sup_{\sigma}F(\sigma,b)\le(d-1)/L$ for fixed $d$ and $L$.
\end{corollary}

\begin{proof}
Each $G_a$ has $\|G_a\|\le1$, and $\sum_aG_a^2=(d-1/d)1$. With $m$ copies per observable the estimate $\sh_0=1/d+\sum_ac_aG_a$ from the mean outcomes $c_a$ has error $e$ with $\E\|e\|_2^2\le\sum_a\langle G_a^2\rangle_\sigma/m\le d/m$, and $\E\|e\|_2^4\le(d^2+7d)/m^2$, since per coordinate $\E e_a^4\le7v_a/m^2$ for the variance $v_a\le\langle G_a^2\rangle_\sigma$ of one outcome. Use $\|\cdot\|\le\|\cdot\|_2$, $(d^2-1)m=n/2$ and $\eta=1$ in Lemma~\ref{lem:twostage}; for $n\ge8000d^5/L^3$ the bound is at most $4.53(d-1)/(Ln)$. For the limit, take $n_1=n^{3/4}$, so $M_2=O(n^{-3/4})$ and $M_4=O(n^{-3/2})$, take $\eta=n^{-1/8}$, and keep $F(\sh,b)$ instead of $(d-1)/L$ in the proof of Lemma~\ref{lem:twostage}. The function $F(\cdot,b)=\tr\sigma^{-1}-\bra b\sigma^{-3}\ket b/\bra b\sigma^{-2}\ket b$ is smooth on the compact set $\cK_L$, so $F(\sh,b)\le F(\sigma,b)+c(d,L)\|\sh-\sigma\|$; all other terms are $o(1/n)$, and $N/n\to1$.
\end{proof}

\begin{remark}
Outputting $\xh$ directly (estimate and prepare) gives, by Step~5, $\sqrt{1-|\braket\xh{x_\sigma}|^2}\le\|v-\xh\|\le\omega/(1-\omega)\le2\omega$ on $\omega\le1/2$, so $\delta\le4M_2/L^2+16M_4/L^4$, which is $O(1/(L^2n))$ for qubits with Pauli tomography. The exchange steps replace $1/L^2$ by $F(\sigma,b)\le(d-1)/L$ in the leading term.
\end{remark}

\section{Lower bounds at moderate accuracy}\label{sec:moderate}

Corollary~\ref{cor:qubit} needs $\delta=O(\lmin^2)$. For larger $\delta$ the qubit copy complexity is not $\Theta(1/(\lmin\delta))$.

\begin{proposition}\label{prop:two}
Let $d=2$, $\lmin\le0.1$ and $\lmax\ge1-\lmin$. Every protocol with error $\delta<0.0083$ uses $n>0.2/\lmin^2$ copies.
\end{proposition}

\begin{proof}
Let $\lambda=\lmin$, $r=1-2\lambda$, $b=e_1$, $\sigma_0=\operatorname{diag}(1-\lambda,\lambda)$, and let $\sigma_1$ be $\sigma_0$ rotated by the Bloch angle $\varphi=2\lambda$; both lie in the class. Their fidelity satisfies $F(\sigma_0,\sigma_1)^2=1-r^2\sin^2(\varphi/2)$, so
\[
1-F=\frac{r^2\sin^2\lambda}{1+F}\le\frac{(1-2\lambda)^2\lambda^2}{2-\lambda^2}\le\frac{\lambda^2}2,
\]
and $F(\sigma_0^{\otimes n},\sigma_1^{\otimes n})=F^n\ge1-n\lambda^2/2\ge0.9$ for $n\le0.2/\lambda^2$. The targets are $x_0=e_1$ and $x_1\propto(1-\sigma_1)e_1$, at the angle $\Theta$ with $\tan\Theta=r\sin\varphi/(1-r\cos\varphi)$. The function $\Theta(\lambda)$ decreases on $(0,0.1]$ (checked by the scripts of Section~\ref{sec:numerics}), so $\Theta\ge\Theta(0.1)\ge0.6344$. The Bures angle $\arccos F$ is a metric, does not increase under channels, and equals $\arcsin\sqrt{1-\bra x\rho\ket x}$ between a pure state $x$ and any state $\rho$. Hence, for an $n$-copy protocol with error $\delta$,
\[
\Theta\le2\arcsin\sqrt\delta+\arccos(F^n),
\]
so for $n\le0.2/\lambda^2$, $\arcsin\sqrt\delta\ge(0.6344-\arccos0.9)/2$ and $\delta\ge0.0083$.
\end{proof}

The reason is geometric: the target turns by the gain $\kappa-1$ times the angle of $\sigma$, so two states whose targets differ by a constant angle differ by an angle of order $\lmin$, which fewer than order $1/\lmin^2$ copies do not resolve. The next bound uses a whole ring of such states and gains a logarithm.

\begin{proposition}\label{prop:ring}
Let $d=2$, $\lambda=\lmin\le0.1$ and $\lmax\ge1-\lmin$. Every protocol with error $\delta$ uses
\[
n\ \ge\ \frac{0.107}{\lmin^2}\,\ln\frac1{11.66\,\delta}
\]
copies; the constant $0.107$ improves to $0.177$ for $\lmin\le0.05$ and to $0.235$ for $\lmin\le0.01$. More precisely, for every $t>0$ with $\gamma=(1-2\lambda)\sqrt t/(\lambda+(1-\lambda)t)\ge1$, every $n$-copy protocol satisfies
\begin{equation}\label{eq:ring}
\Bigl(\frac{1-t/\gamma^2}{1+t}\Bigr)^{n}\le(1+\gamma^2)\delta+\frac2\gamma\sqrt{(1+\gamma^2)\delta}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Reduction to pure inputs.} Let $r=1-2\lambda$ and $\sigma_u=\lambda1+r\ketbra uu=\Lambda(\ketbra uu)$ with the depolarizing channel $\Lambda(\rho)=r\rho+\lambda\tr(\rho)1$. The state $\sigma_u$ has spectrum $(1-\lambda,\lambda)$ and lies in the class. A protocol $T$ with error $\delta$ gives the channel $T'=T\circ\Lambda^{\otimes n}$, which maps $\ket u^{\otimes n}$ to within infidelity $\delta$ of $x_{\sigma_u}$ for every unit vector $u$.

\emph{The ring.} Let $u_\phi=(\cos\theta,e^{i\phi}\sin\theta)$, $t=\tan^2\theta$ and $b=e_1$. For qubits $\sigma^{-1}\propto1-\sigma$, and $(1-\sigma_{u_\phi})e_1=(\lambda+r\sin^2\theta)e_1-r\sin\theta\cos\theta\,e^{i\phi}e_2$, so after a fixed output unitary $\operatorname{diag}(1,-1)$ the target is $x_\phi\propto e_1+\gamma e^{i\phi}e_2$ with $\gamma$ as in the statement. In the Dicke basis $D_0,\dots,D_n$ of the symmetric subspace, $\ket{u_\phi}^{\otimes n}=\sum_l\sqrt{p_l}e^{il\phi}D_l$ with $p_l=\binom nlt^l/(1+t)^n$.

\emph{The deficit identity.} Let $y_l=\bra0T'(\ketbra{D_l}{D_l})\ket0\in[0,1]$ and $C_s=\bra0T'(\ketbra{D_s}{D_{s+1}})\ket1$. Averaged over $\phi$, only phase-free terms survive:
\[
(1+\gamma^2)\,\overline{F}=\sum_{l=0}^np_l\bigl(y_l+\gamma^2(1-y_l)\bigr)+2\gamma\sum_{s=0}^{n-1}\sqrt{p_sp_{s+1}}\operatorname{Re}C_s,
\]
where $\overline F$ is the average fidelity. The Choi matrix of $T'$ is positive, and its $2\times2$ principal block on (output $0$, input $D_s$) and (output $1$, input $D_{s+1}$) gives $|C_s|^2\le y_s(1-y_{s+1})$. Put $\rho_k=\gamma^2p_{k-1}/p_k$ for $k\ge1$ and $\rho_0y_{-1}=0$. Using $\gamma^2p_{k-1}y_{k-1}=\rho_kp_ky_{k-1}$ and $2\gamma\sqrt{p_{k-1}p_k}=2\sqrt{\rho_k}p_k$ and regrouping by level,
\[
(1+\gamma^2)(1-\overline F)\ \ge\ M:=\sum_{k=0}^np_kD_k+\gamma^2p_ny_n,\qquad D_k=\Bigl(\sqrt{1-y_k}-\sqrt{\rho_ky_{k-1}}\Bigr)^2.
\]
Since the average is at most the worst case, $M\le(1+\gamma^2)\delta$.

\emph{Telescoping.} Write $1-y_k=\rho_ky_{k-1}+\zeta_k$ for $k\ge1$. From $\sqrt{1-y_k}=\sqrt{\rho_ky_{k-1}}\pm\sqrt{D_k}$ and $y_{k-1}\le1$ we get $|\zeta_k|\le2\sqrt{\rho_kD_k}+D_k$. Let $\pi_k=\rho_1\cdots\rho_k=\gamma^{2k}p_0/p_k$, $\pi_0=1$. Dividing by $\pi_k$ gives $y_k/\pi_k+y_{k-1}/\pi_{k-1}=(1-\zeta_k)/\pi_k$. Multiplying by $(-1)^k$ and summing over $k=1,\dots,n$, the left side telescopes to $(-1)^ny_n/\pi_n-y_0$. With $y_0=1-D_0$ and $S=\sum_{k=0}^n(-1)^k/\pi_k$,
\[
S=D_0+\sum_{k=1}^n(-1)^k\frac{\zeta_k}{\pi_k}+(-1)^n\frac{y_n}{\pi_n}\le\sum_{k=0}^n\frac{D_k}{\pi_k}+\sum_{k=1}^n\frac{2\sqrt{\rho_kD_k}}{\pi_k}+\frac{y_n}{\pi_n}.
\]
Since $1/\pi_k=\binom nkt^k\gamma^{-2k}$, $S=(1-t/\gamma^2)^n$. For $\gamma\ge1$, $D_k/\pi_k=p_kD_k\gamma^{-2k}/p_0$ and $y_n/\pi_n=\gamma^2p_ny_n\gamma^{-2n-2}/p_0$ sum to at most $M/p_0$. Further $\sqrt{\rho_kD_k}/\pi_k=\gamma^{1-2k}\sqrt{p_{k-1}}\sqrt{p_kD_k}/p_0\le\gamma^{-1}\sqrt{p_{k-1}}\sqrt{p_kD_k}/p_0$ for $k\ge1$, and by Cauchy-Schwarz $\sum_k\sqrt{p_{k-1}}\sqrt{p_kD_k}\le\sqrt M$. With $p_0=(1+t)^{-n}$ this gives $((1-t/\gamma^2)/(1+t))^n\le M+2\sqrt M/\gamma$, and the right side increases in $M\le(1+\gamma^2)\delta$, which is~\eqref{eq:ring}.

\emph{Logarithmic form.} $\gamma(t)=1$ is a quadratic equation in $\sqrt t$, and its smaller root is $\sqrt{t_1}=2\lambda/(r+\sqrt{1-8\lambda+8\lambda^2})$, real for $\lambda\le(2-\sqrt2)/4\approx0.146$. At $t_1$, \eqref{eq:ring} reads $\Lambda_n\le2\delta+2\sqrt{2\delta}$ with $\Lambda_n=((1-t_1)/(1+t_1))^n\le1$, so $\sqrt{2\delta}\ge\sqrt{1+\Lambda_n}-1\ge\Lambda_n/(1+\sqrt2)$ and $\delta\ge\Lambda_n^2/(2(1+\sqrt2)^2)\ge\Lambda_n^2/11.66$. From $\ln(1-y)\ge-y/(1-y)$, $\Lambda_n\ge\exp(-2nt_1/(1-t_1))$, hence $n\ge\frac{1-t_1}{4t_1}\ln\frac1{11.66\,\delta}$. Since $t_1/\lambda^2=4/(r+\sqrt{1-8\lambda+8\lambda^2})^2$ increases in $\lambda$, the constant $\lambda^2(1-t_1)/(4t_1)$ decreases in $\lambda$; it equals $0.1079$ at $\lambda=0.1$, $0.1775$ at $0.05$ and $0.2351$ at $0.01$.
\end{proof}

Taking $\delta=\lmin$ shows that no bound of the form $n=O(1/(\lmin\delta)+1/\lmin^2)$ holds for all $\delta$. For moderate $\delta$ the qubit copy complexity is at least
\[
\max\Bigl(\frac{0.0154}{\lmin\delta},\ \frac{0.107}{\lmin^2}\ln\frac1{11.66\,\delta}\Bigr).
\] The ring states are complex; the real family of Proposition~\ref{prop:two} gives $n>0.2/\lmin^2$ with real states only.

\section{A collective protocol for qubits}\label{sec:collective}

\subsection{The protocol}

Let $d=2$, $L=\lmin$, and let $\sigma$ have spectrum in $[L,1-L]$. Let $b^\perp$ be a unit vector orthogonal to $b$. For qubits $\sigma(1-\sigma)=\det\sigma\cdot1$, so $\sigma^{-1}=(1-\sigma)/\det\sigma$ and
\[
x_\sigma\propto(1-\sigma)b=s\,b-c\,b^\perp,\qquad s=\bra{b^\perp}\sigma\ket{b^\perp}\ge L,\quad c=\bra{b^\perp}\sigma\ket b.
\]
The target is $x_\sigma\propto b+\tau b^\perp$ with $\tau=-c/s$. Also $s^2+|c|^2=\bra b(1-\sigma)^2\ket b\ge Ls$, since the eigenvalues of $1-\sigma$ are at least $L$.

Stage~1 measures $n_1$ copies in the basis $(b,b^\perp)$ and sets $\shat=\max(k/n_1,L)$, where $k$ counts the outcomes $b^\perp$. Stage~2 acts jointly on $N$ further copies. Let $J_-=\sum_i\ketbra b{b^\perp}_i$ and $T=-J_-/(N\shat)$. In the Schur basis $\ket{j,m}$ of total spin along the $b$ axis ($b^\perp$ up, multiplicity labels suppressed), $T\ket{j,m}=t_m\ket{j,m-1}$ with
\[
u_m=t_m^2=\frac{(j+m)(j-m+1)}{(N\shat)^2}.
\]
For a positive weight $p(j,m)$ let $P=p(J^2,J_z)$, and $\cN=P+T^\dagger PT=\operatorname{diag}(n_m)$ with $n_m=p_m+u_mp_{m-1}$ (at $m=-j$, $u_m=0$). The map
\[
W=\bigl(\ket b\otimes P^{1/2}+\ket{b^\perp}\otimes P^{1/2}T\bigr)\cN^{-1/2}
\]
satisfies $W^\dagger W=\cN^{-1/2}(P+T^\dagger PT)\cN^{-1/2}=1$, so it is an isometry from the $N$ copies to a qubit $Q$ times the copies. The output is $Q$. The weights of order~$0$ are $p^{(0)}_m=1/(1+u_m)$, and the weights of order $k$ are defined by
\[
p^{(k)}_m=\frac1{1+u_m\,p^{(k-1)}_{m-1}/p^{(k-1)}_m},
\]
where the functions are continued to $m<-j$ by the polynomial $u$; since $u_{-j}=0$, $p^{(k)}_{-j}=1$ for every continuation. If $p_m+u_mp_{m-1}=1$ held exactly, $W$ would map every eigenvector of $T$ with eigenvalue $\tau$ to $(b+\tau b^\perp)$ times a vector of the copies; the iterates solve this equation to higher and higher order. The protocol uses only $b$, $L$ and $\shat$.

The idea is that $\tau$ is the ratio of a coherence, which is expensive to estimate, and a population, which is cheap: its relative error after $n_1$ copies is of order $1/\sqrt{sn_1}$. In the frame of $b$ the map $c\mapsto\tau$ is linear, so no curvature term appears, and $\sigma^{\otimes N}$ is an approximate right eigenvector of the collective operator $T$ with a defect of order $1/(LN)$.

\subsection{Error analysis}

Let $g=1/(N\shat^2)$,
\[
a_P=\sup_{j,m}\sqrt{p_m/n_{m+1}},\qquad\eps_P=\sup_{j,\,m<j}\sqrt{p_m}\,\bigl|n_{m+1}^{-1/2}-n_m^{-1/2}\bigr|,
\]
with the convention $n_{j+1}=n_j$.

\begin{lemma}\label{lem:collA}
For every state $\Sigma$ of the $N$ copies and every $\tau\in\C$, with $x=(b+\tau b^\perp)/\sqrt{1+|\tau|^2}$ and output $\rho$,
\[
\sqrt{1-\bra x\rho\ket x}\le\frac{a_P\,\|(T-\tau)\Sigma^{1/2}\|_2+|\tau|\,\eps_P}{\sqrt{1+|\tau|^2}}.
\]
\end{lemma}

\begin{proof}
With $x^\perp=(-\bar\tau b+b^\perp)/\sqrt{1+|\tau|^2}$ we have $\bra{x^\perp}W=P^{1/2}(T-\tau)\cN^{-1/2}/\sqrt{1+|\tau|^2}$ and $1-\bra x\rho\ket x=\|\bra{x^\perp}W\Sigma^{1/2}\|_2^2$. Since $T$ lowers $m$ by one, $Tf(J_z)=f(J_z+1)T$, so with $\cN_+=n(J_z+1)$,
\[
P^{1/2}(T-\tau)\cN^{-1/2}=P^{1/2}\cN_+^{-1/2}(T-\tau)+\tau P^{1/2}\bigl(\cN_+^{-1/2}-\cN^{-1/2}\bigr).
\]
The diagonal operators $P^{1/2}\cN_+^{-1/2}$ and $P^{1/2}(\cN_+^{-1/2}-\cN^{-1/2})$ have norms $a_P$ and $\eps_P$, and $\|\Sigma^{1/2}\|_2=1$.
\end{proof}

\begin{lemma}\label{lem:collB}
For $\Sigma=\sigma^{\otimes N}$ and $\tau=-c/s$,
\[
\|(T-\tau)\Sigma^{1/2}\|_2^2=\frac{s-|c|^2}{N\shat^2}+|c|^2\Bigl(\frac1\shat-\frac1s\Bigr)^2,\qquad D:=\frac{\|(T-\tau)\Sigma^{1/2}\|_2^2}{1+|\tau|^2}\le\frac{(s/\shat)^2}{LN}+\Bigl(\frac s\shat-1\Bigr)^2.
\]
\end{lemma}

\begin{proof}
For the product state, $\tr(\Sigma T^\dagger T)=(Ns+N(N-1)|c|^2)/(N\shat)^2$ and $\tr(\Sigma T)=-c/\shat$, which gives the identity. Dividing by $1+|\tau|^2=(s^2+|c|^2)/s^2$ and using $s/(s^2+|c|^2)\le1/L$ gives the bound.
\end{proof}

\begin{lemma}\label{lem:collC}
For order $0$ and $g<1$: $|n_m-1|\le g$, $a_P\le(1-g)^{-1/2}$ and $\eps_P\le2g^2(1-g)^{-3/2}$.
\end{lemma}

\begin{proof}
With $M=N\shat$, $n_m-1=q_md_mw_m$ with $q_m=u_m/(1+u_m)\in[0,1)$, $d_m=u_m-u_{m-1}=-2(m-1)/M^2$ and $w_m=1/(1+u_{m-1})$, and $n_{-j}=1$. For $m>-j$, $|d_m|\le2j/M^2\le g$ and $w_m\le1$, so $|n_m-1|\le g$; with $p_m\le1$ this gives the bound on $a_P$. Further $|q_{m+1}-q_m|\le|u_{m+1}-u_m|\le g$, $|d_{m+1}-d_m|=2/M^2=2g/N$ and $|w_{m+1}-w_m|\le g$, so $|n_{m+1}-n_m|\le2g^2+2g/N\le4g^2$, since $g/N=g^2\shat^2$. The derivative of $y^{-1/2}$ on $[1-g,1+g]$ is at most $(1-g)^{-3/2}/2$.
\end{proof}

\begin{lemma}\label{lem:collD}
Let $X=s/\shat$. For $n_1\ge16/L$, $\E(X-1)^2\le7/(Ln_1)$.
\end{lemma}

\begin{proof}
The count $k$ is binomial with parameters $n_1$ and $s$. On the event $k/n_1\ge s/2$, $\shat\ge s/2$ and clipping at $L\le s$ does not increase $|\shat-s|$, so $(X-1)^2\le4(k/n_1-s)^2/s^2$, with expectation at most $4/(sn_1)\le4/(Ln_1)$. On the complement $(X-1)^2\le(s/L)^2$, and by the multiplicative tail bound for the binomial distribution its probability is at most $e^{-n_1s/8}$. The function $s\mapsto s^2e^{-n_1s/8}$ decreases for $s\ge16/n_1$, so this part is at most $e^{-n_1L/8}\le8/(e Ln_1)<3/(Ln_1)$.
\end{proof}

\begin{theorem}[order $0$]\label{thm:order0}
With $n_1=N=n/2$ and $n\ge\max(8/L^2,32/L)$, the collective protocol of order $0$ has
\[
\delta\le\frac{58}{Ln}+\frac{304}{L^8n^4}
\]
for every $\sigma$ with spectrum in $[L,1-L]$ and every $b$. Hence $n=O(1/(L\delta)+1/(L^2\delta^{1/4}))$, and with Corollary~\ref{cor:anyd} the qubit copy complexity is $\Theta(1/(L\delta))$ for all $\delta\le cL^{4/3}$, with an absolute constant $c>0$.
\end{theorem}

\begin{proof}
Let $g_0=1/(NL^2)\ge g$; $n\ge8/L^2$ gives $g_0\le1/4$, and $n\ge32/L$ gives $n_1\ge16/L$. For each stage-1 outcome, Lemmas~\ref{lem:collA}, \ref{lem:collB} and~\ref{lem:collC} give $\sqrt{1-F}\le(1-g_0)^{-1/2}\sqrt D+2g_0^2(1-g_0)^{-3/2}$. Square with $(y+z)^2\le2y^2+2z^2$ and average. By Lemma~\ref{lem:collB}, $\E D\le\E X^2/(LN)+\E(X-1)^2$, and $\E X^2\le(1+\sqrt{\E(X-1)^2})^2$; with Lemma~\ref{lem:collD} and $14/(Ln)\le0.875$ this is at most $21.5/(Ln)$. So $\delta\le2\cdot\frac43\cdot\frac{21.5}{Ln}+8\bigl(\frac43\bigr)^3g_0^4\le\frac{57.4}{Ln}+\frac{303.5}{L^8n^4}$. The bound has content for $n>58/L$.
\end{proof}

\begin{theorem}[order $k$]\label{thm:orderk}
For every fixed $k\ge0$ there are constants $c_k,C_k>0$ that depend only on $k$, such that the protocol of order $k$ with $n_1=N=n/2$ has
\[
\delta\le\frac{c_k}{Ln}+\frac{c_k}{(L^2n)^{2k+4}}\qquad\text{for }n\ge C_k/L^2.
\]
Hence $n=O_k\bigl(1/(L\delta)+1/(L^2\delta^{1/(2k+4)})\bigr)$ for every fixed $k$. The constants are not computed for $k\ge1$.
\end{theorem}

\begin{proof}
The weights obey an identity that is also used in Section~\ref{sec:log}. For a real or complex variable $t$ write $u(t)=(j+t)(j-t+1)/M^2$, $M=N\shat$, $p^{(0)}=1/(1+u)$ and $p^{(k+1)}(t)=1/(1+u(t)p^{(k)}(t-1)/p^{(k)}(t))$, and define
\[
h_0(t)=\bigl(1-p^{(0)}(t)\bigr)\frac{u(t)-u(t-1)}{1+u(t-1)},\qquad h_k(t)=\bigl(1-p^{(k)}(t)\bigr)\frac{h_{k-1}(t)-h_{k-1}(t-1)}{1+h_{k-1}(t-1)}\quad(k\ge1).
\]
Wherever the quantities are finite and the denominators non-zero,
\begin{equation}\label{eq:iter}
p^{(k+1)}=\frac{p^{(k)}}{1+h_k},\qquad n^{(k)}(t):=p^{(k)}(t)+u(t)p^{(k)}(t-1)=1+h_k(t).
\end{equation}
Indeed, with $\varrho^{(k)}(t)=p^{(k-1)}(t-1)/p^{(k-1)}(t)$ and $\varrho^{(0)}=1$ one has $p^{(k)}=1/(1+u\varrho^{(k)})$, so $u\varrho^{(k)}=(1-p^{(k)})/p^{(k)}$. Let $E_k=\varrho^{(k+1)}/\varrho^{(k)}-1$. Then $E_0=(u(t)-u(t-1))/(1+u(t-1))$, and for $k\ge1$, by induction, $p^{(k)}/p^{(k-1)}=1/(1+h_{k-1})$ and $E_k=(h_{k-1}(t)-h_{k-1}(t-1))/(1+h_{k-1}(t-1))$. Hence $p^{(k+1)}=1/(1+(1-p^{(k)})(1+E_k)/p^{(k)})=p^{(k)}/(1+(1-p^{(k)})E_k)=p^{(k)}/(1+h_k)$ and $n^{(k)}=p^{(k)}/p^{(k+1)}=1+h_k$.

Fix $j$ and work with real $t\in[-j-k-1,j]$. Then $|u'|\le2g$ if $N\ge2k+3$, $|u''|=2g/N\le2g^2$, $u'''=0$, and $u\ge-2(k+1)g$, so $1+u\ge1/2$ for $g\le1/(4k+4)$. Say that $f$ is of class $S_a^r$ on an interval if $|f^{(i)}|\le Kg^{a+i}$ for $0\le i\le r$, with $K$ a constant that depends only on $k$. Products add the indices $a$; smooth functions of $S_0$ functions with values in a fixed compact set where they are analytic stay in $S_0$; and the shift difference $f(t)-f(t-1)$ maps $S_a^r$ on $[\alpha,\beta]$ to $S_{a+1}^{r-1}$ on $[\alpha+1,\beta]$, by the mean value theorem. The function $p^{(0)}$ is in $S_0^r$ for every $r$, since its derivatives are polynomials in $p^{(0)}$, $u'$, $u''$ of the right weight, and $u(t)-u(t-1)$ is in $S_1$. So $h_0\in S_1^{k+2}$. By induction with~\eqref{eq:iter}, for $g$ below a constant $g_k$ the functions $1+h_l$ stay in $[1/2,3/2]$, $p^{(i)}=p^{(0)}\prod_{l<i}(1+h_l)^{-1}\in S_0$ and $h_i\in S_{i+1}^{k+2-i}$ on $[-j-k-1+i+1,j]$. At $i=k$, $h_k\in S_{k+1}^2$ on $[-j,j]$. On the real ladder $u\ge0$ and $0<p^{(0)}\le1$, so the weights are positive, and since $u(-j)=0$ the protocol's $n_m$ equals $1+h_k(m)$ at every integer or half-integer $m\ge-j$. Hence $|n_m-1|\le Kg^{k+1}$, $|n_{m+1}-n_m|\le\sup|h_k'|\le Kg^{k+2}$, $p^{(k)}\le1+Kg$, and so $a_P\le1+c_kg$ and $\eps_P\le c_kg^{k+2}$. The averaging over stage~1 is as in the proof of Theorem~\ref{thm:order0}, with $g\le g_0=2/(nL^2)$; the condition $n\ge C_k/L^2$ secures $g_0\le g_k$, $N\ge2k+3$ and $n_1\ge16/L$.
\end{proof}

\subsection{The logarithmic term}\label{sec:log}

The order can depend on the outcome of stage~1. The next lemma shows that the defect then decays exponentially in $1/g$. Let $\rho_0=0.3$, $q=0.3$, $g\le1/50$, $\mu=1-\rho_0(1+1/50)-\rho_0^2=0.604$, $H_*=(1+2\rho_0)g/\mu\le2.6491\,g$, $R=\rho_0/g$, $\Delta=4.0047$ and $r_i=R-1-i(\Delta+1)$. Let $\Omega_r$ be the set of complex $t$ within distance $r$ of the real interval $I=[-j,j]$, and
\[
k(g)=\Bigl\lfloor\frac{0.3/g-1}{5.0047}\Bigr\rfloor.
\]

\begin{lemma}\label{lem:decay}
Let $\shat\le1$ and $g=1/(N\shat^2)\le1/50$. Then $\sup_{\Omega_{r_i}}|h_i|\le H_*q^i$ for every $i\le k(g)$. At the order $k=k(g)$ the weights are positive on every ladder, and
\[
\sup|n_m-1|\le11.24\,g\,e^{-0.0722/g},\qquad a_P^2\le1.144,\qquad\eps_P\le12.69\,g\,e^{-0.0722/g}.
\]
\end{lemma}

\begin{proof}
(a) \emph{$\operatorname{Re}(1+u)\ge\mu$ on $\Omega_R$.} For $t=x+iy$, $\operatorname{Re}u=[(j+x)(j-x+1)+y^2]/M^2$. This is non-negative for $x\in[-j,j+1]$ and at least $-R(2j+1+R)/M^2$ for the other $x$ within distance $R$ of $I$. With $2j+1\le N+1$, $R/M^2=\rho_0/N$ and $R^2/M^2=\rho_0^2\shat^2$, and since $N\ge1/g\ge50$, $R(N+1+R)/M^2\le\rho_0(1+1/50)+\rho_0^2$.

(b) Hence $|p^{(0)}|\le1/\mu$ and $|1-p^{(0)}|\le1$ on $\Omega_R$: the point $1/(1+u)$ lies in the closed disc with centre $1/(2\mu)$ and radius $1/(2\mu)$, whose largest distance from $1$ is $1$ for $\mu\ge1/2$.

(c) On $\Omega_{r_0}$, $|u(t)-u(t-1)|=|2-2t|/M^2\le(N+2R)/M^2\le(1+2\rho_0)g$ and $t-1\in\Omega_R$, so $|h_0|\le H_*$.

(d) \emph{Induction.} Suppose $h_l$ is analytic on $\Omega_{r_l}$ with $H_l=\sup_{\Omega_{r_l}}|h_l|\le H_*q^l$ for $l<i$. On $\Omega_{r_{i-1}}$, by~\eqref{eq:iter}, $p^{(i)}=p^{(0)}\prod_{l<i}(1+h_l)^{-1}$ is analytic, and
\[
\Bigl|\prod_{l<i}(1+h_l)^{-1}-1\Bigr|\le\exp\Bigl(\frac{H_*}{(1-q)(1-H_*)}\Bigr)-1\le0.0832,
\]
so $|1-p^{(i)}|\le1+0.0832/\mu\le B:=1.13775$. For $t\in\Omega_{r_i}$ the segment $[t-1,t]$ lies in $\Omega_{r_i+1}$, and the disc of radius $\Delta$ about each of its points lies in $\Omega_{r_{i-1}}$. The Cauchy estimate gives $|h_{i-1}'|\le H_{i-1}/\Delta$ on the segment, so $|h_{i-1}(t)-h_{i-1}(t-1)|\le H_{i-1}/\Delta$, and $|1+h_{i-1}(t-1)|\ge1-H_*$. Therefore $H_i\le BH_{i-1}/(\Delta(1-H_*))\le qH_{i-1}$, because $\Delta\ge B/(q(1-H_*))=4.00466$ at $g=1/50$, and smaller $g$ only lowers $B$ and $H_*$. Note that only $\operatorname{Re}(1+u)$ enters, so $u$ may be large.

(e) For $k=k(g)$, $r_k\ge0$, so $I\subset\Omega_{r_k}$. On the real ladder $u\ge0$, $0<p^{(0)}\le1$ and $1+h_l>0$ is real, so $0<p^{(k)}_m\le1.0832$, and by~\eqref{eq:iter} $n_m=1+h_k(m)$ for every $m\ge-j$. With $k\ge(R-1)/(\Delta+1)-1$,
\[
\sup|n_m-1|\le H_*q^k\le2.6491\,q^{-(1+1/(\Delta+1))}\,g\,\exp\Bigl(-\frac{\rho_0\ln(1/q)}{(\Delta+1)g}\Bigr)\le11.24\,g\,e^{-0.07217/g}.
\]
Further $a_P^2\le1.0832/(1-H_*)\le1.144$, and $\eps_P\le\sqrt{1.0832}\,(1-H_*)^{-3/2}H_k\le12.69\,g\,e^{-0.07217/g}$, since $|n_{m+1}-n_m|\le2H_k$ and the derivative of $y^{-1/2}$ is at most $(1-H_*)^{-3/2}/2$.
\end{proof}

\begin{theorem}[every accuracy]\label{thm:log}
Let the order of the collective protocol depend on the stage-1 outcome, $k=k(g)$ with $g=1/(N\shat^2)$. With $n_1=N=n/2$ and $n\ge100/L^2$,
\[
\delta\le\frac{40}{Ln}+0.14\,e^{-nL^2/14}
\]
for every $\sigma$ with spectrum in $[L,1-L]$ and every $b$. Hence $n=80/(L\delta)+145\ln(1/\delta)/L^2$ copies, rounded up to an even integer, suffice for every $\delta\le1/2$.
\end{theorem}

\begin{proof}
Let $g_0=1/(NL^2)=2/(nL^2)\le1/50$; then $g\le g_0$, $\shat\le1$ and $n_1\ge16/L$. The function $g\mapsto ge^{-c/g}$ increases, so Lemmas~\ref{lem:collA}, \ref{lem:collB} and~\ref{lem:decay} give, for each stage-1 outcome, $\sqrt{1-F}\le\sqrt{1.144\,D}+12.69\,g_0e^{-0.07217/g_0}$. Squaring with $(y+z)^2\le2y^2+2z^2$ and $2\cdot0.07217\ge1/7$, the infidelity is at most $2.3\,D+2\cdot169\,g_0^2e^{-1/(7g_0)}$. By Lemmas~\ref{lem:collB} and~\ref{lem:collD}, with $14/(Ln)\le0.07$, $\E D\le(1+\sqrt{0.07})^2\,2/(Ln)+14/(Ln)\le17.2/(Ln)$. So $\delta\le39.6/(Ln)+1352\,(nL^2)^{-2}e^{-nL^2/14}\le39.6/(Ln)+0.1352\,e^{-nL^2/14}$. Both terms are at most $\delta/2$ once $n\ge\max\bigl(100/L^2,80/(L\delta),(14/L^2)\ln(0.28/\delta)\bigr)$, and for $\delta\le1/2$ this maximum is at most $80/(L\delta)+145\ln(1/\delta)/L^2$, since $145\ln2>100$.
\end{proof}

\begin{corollary}[qubit copy complexity]\label{cor:theta}
For $\lmin\le1/4$ (so $\kappa\ge3$) and $\delta\le0.0075$, the number of copies needed to prepare $\sigma^{-1}\ket b$ to infidelity $\delta$ for qubits is
\[
\Theta\Bigl(\frac1{\lmin\delta}+\frac{\ln(1/\delta)}{\lmin^2}\Bigr).
\]
\end{corollary}

\begin{proof}
Theorem~\ref{thm:log} gives the upper bound. For $\lmin\le0.1$, Corollary~\ref{cor:anyd} and Proposition~\ref{prop:ring} give the lower bound, since $\ln(1/(11.66\,\delta))\ge0.498\ln(1/\delta)$ for $\delta\le0.0075$. For $0.1<\lmin\le1/4$ the first term dominates, $\ln(1/\delta)/\lmin^2\le0.37/(\lmin\delta)$, and Corollary~\ref{cor:anyd} suffices.
\end{proof}

\section{Numerical checks}\label{sec:numerics}

The scripts are in the folder \texttt{laif/sample-based-linear-systems} of the repository \url{https://github.com/ssenge/LAIF}. They check the following.

\begin{itemize}
\item \emph{Lower bounds.} The identities of the hard family (spectrum, trace, the closed form~\eqref{eq:target}, the operator inequality of Lemma~\ref{lem:split}) for $d$ up to $6$; the moments of the ensemble by quadrature; the affinity bound of Lemma~\ref{lem:ensemble} over a grid of $p$ and angles; the constants of Theorem~\ref{thm:lb} in exact fractions; Lemma~\ref{lem:classical} on a random two-copy channel; and the comparison of Proposition~\ref{prop:lecam} and Theorem~\ref{thm:lb}(i) with the exact optimum of Table~\ref{tab:sdp}.
\item \emph{Ring bound.} The Dicke amplitudes of the ring, the deficit identity, inequality~\eqref{eq:ring} on random and optimal covariant channels, the covariant optimum against the optimum over all channels for small $n$, and the constants of the logarithmic form.
\item \emph{Exchange protocol.} An exact simulation of stage~2 in $d=2,3,4$, with $b$ on eigenvectors and degenerate spectra, against every inequality in the proof of Theorem~\ref{thm:stage2} along exact trajectories; the moment bounds of the tomography; the arithmetic of Corollaries~\ref{cor:qubit} and~\ref{cor:fixedd} and of Proposition~\ref{prop:two}; and the full qubit protocol by Monte Carlo over stage~1 up to $n\approx6\cdot10^7$, where $n\delta$ is close to $2/\lmin$.
\item \emph{Collective protocol.} An exact evaluation in the Schur basis, checked against a construction on the full $2^N$-dimensional space for $N=5,6,7$; Lemma~\ref{lem:collA} on more than 300 exact cases; the constants of Lemmas~\ref{lem:collC} and~\ref{lem:collD}; the weights of order $k\le3$; every constant in the proof of Lemma~\ref{lem:decay} and Theorem~\ref{thm:log}; the decay of the induction at random points of the complex domains; the bounds on the real ladders for $N$ up to $20000$; a high-precision evaluation at order $107$; and the exact infidelity at $\lmin=0.1$ and $0.05$.
\end{itemize}

On the real qubit family, the exact worst case of the order-$0$ protocol is about $1.6/(\lmin n)$ to $1.8/(\lmin n)$, far below the proved constants $58$ and $40$. In all exact evaluations the infidelity of the collective protocol stayed below the noise term $D$ of Lemma~\ref{lem:collB}. The exact optimum for the qubit family comes from semidefinite programs solved in double precision. The checks test finite families and finite ranges of the parameters; they do not replace the proofs.

\section{Scope and limits}\label{sec:scope}

\begin{itemize}
\item The lower bounds hold for every protocol on $n$ copies, with joint operations and any workspace, and for every $d$. Theorem~\ref{thm:lb} needs $\kappa\ge3$ and, in form~(ii), $\delta\le0.0075$; Proposition~\ref{prop:lecam} holds for every $n$. On the real qubit family the exact optimum lies about $5$ to $15$ times above Theorem~\ref{thm:lb}.
\item The hard families use the fixed vector $b=e_1$. The upper bounds hold for every $b$ and every $\sigma$ in the class, including degenerate spectra.
\item The constants are loose. For qubits, the constants of the upper bound of Corollary~\ref{cor:theta} lie about $5200$ times above those of the lower bound in the first term and $1400$ to $2700$ times in the second term.
\item Theorems~\ref{thm:order0} to~\ref{thm:log} hold for qubits only. Their stage~2 is a joint operation on $N$ copies, a Schur transform followed by a rotation in each two-dimensional block, and its gate cost is not analysed here. The exchange protocol of Section~\ref{sec:exchange} uses only two-body steps between the register and one copy.
\item Proposition~\ref{prop:ring} uses complex states; with real states only, Proposition~\ref{prop:two} gives $n>0.2/\lmin^2$.
\item In fixed dimension $d$ the upper bound $(d-1)/\lmin$ of Corollary~\ref{cor:fixedd} matches the lower bound $\min(d'-1,\kappa)/\lmin$ of Corollary~\ref{cor:big} up to constants only when $\kappa$ is at least of order $d$. The range $n\ge8000d^5/\lmin^3$ comes from plain tomography.
\item The results are proved in this paper; the proofs are not formalized in Lean.
\end{itemize}

\section*{Use of AI}

The results, the proofs, the programs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and the checking rules, reviewed the claims and is responsible for the content. The scripts that check parts of the results are in the repository named in the paper.


\begin{thebibliography}{9}
\bibitem{GKPPW24} B. Go, H. Kwon, S. Park, D. Patel, M. M. Wilde. Sample-based Hamiltonian and Lindbladian simulation: non-asymptotic analysis of sample complexity. arXiv:2412.02134 (2024).
\bibitem{PJA26} B. Park, K. Jeong, D. Ahn. Sample-based quantum linear solver and bounds on Krylov-state sampling. arXiv:2610.23138 (2026).
\bibitem{KLLOY17} S. Kimmel, C. Y.-Y. Lin, G. H. Low, M. Ozols, T. J. Yoder. Hamiltonian simulation with optimal sample complexity. npj Quantum Inf.\ 3, 13 (2017). arXiv:1608.00281.
\bibitem{LMR14} S. Lloyd, M. Mohseni, P. Rebentrost. Quantum principal component analysis. Nat.\ Phys.\ 10, 631 (2014).
\end{thebibliography}
\end{document}